\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{036}
\newcommand{\PLversion}{1.0.0}
\hypersetup{
  pdftitle={Imbalance of Latin Rectangles at Fixed and Growing Height},
  pdfauthor={Troy Valiyaparampil},
  pdfsubject={Uniform extremal bounds for the sum of pairwise distance deviations in Latin rectangles},
  pdfkeywords={Latin rectangles, imbalance, permutations, spatial balance}}
\title{Imbalance of Latin Rectangles\\at Fixed and Growing Height}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{27 December 2026}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb{E}}
\newcommand{\Prob}{\mathbb{P}}
\newcommand{\Var}{\operatorname{Var}}
\begin{document}
\maketitle
\begin{abstract}
Sum the distances between two symbols across the rows of a Latin
rectangle. Its imbalance is the sum over all pairs of the absolute
deviations of these totals from their mean. We prove that the minimum
for \(k\times n\) rectangles has order \(n^3\) uniformly for
\(2\le k\le\alpha n\), for every fixed \(0<\alpha<6/\pi^2\).
A cubic upper bound with a coefficient depending on \(\alpha\)
holds for every \(0<\alpha<1\). We rank points on cyclic paths
and repair columns by matchings. The lower bound uses the cosine weights of Ma and Zhang.
At each fixed height \(k\ge2\), the normalized minimum converges.
Combined with an earlier lower bound, our estimates put the limit
between \(1/12\) and \(38\). We give an explicit error bound and
an infimum formula over lists of permutations.
\end{abstract}
\PLsubjects{Latin rectangles, imbalance, permutations, spatial balance}{05B15, 05D40, 05C70}

\section{How the minimum depends on height}

Let \([n]=\{0,\ldots,n-1\}\). In a \(k\times n\) Latin rectangle
each row is a permutation of \([n]\), and each symbol occurs at most
once in each column. Write \(P_j(x)\) for the column of symbol \(x\)
in row \(j\), with \(j\in[k]\). Put
\[
 D_{xy}=\sum_{j\in[k]}|P_j(x)-P_j(y)|,\qquad
 I(P)=\sum_{x<y}\left|D_{xy}-\frac{k(n+1)}3\right|.
\]
For \(n\ge2\), each row has \(n-d\) pairs at each distance \(1\le d<n\),
giving the indicated mean. The score applies to arbitrary permutation
rows, with \(I=0\) at \(n=1\). Its minimum over Latin rectangles is
\(A(k,n)\). Cyclic shifts give such a rectangle whenever \(1\le k\le n\).

Li and Ganesh~\cite[Theorem~5 and \S10(4)]{LiGanesh} proved cubic
growth at fixed height and asked how the constants vary with height
and how the order changes on the way to squares. Our estimates are
uniform up to any fixed proportion below \(\tau=6/\pi^2\).

\begin{theorem}\label{thm:main}
Let \(0<\alpha<\tau\). For
\(n\ge\max\{9,\lceil3/\alpha\rceil\}\) and every integer
\(2\le k\le\alpha n\),
\[
       \frac{\tau-\alpha}{12}\,n^3
       \le A(k,n)\le 2^{54}n^3 .
\]
\end{theorem}

Taking \(\alpha=3/5\) covers \(n\ge9\) and \(2\le k\le 3n/5\).
For fixed \(k\), we can also estimate the limit.

\begin{theorem}[Fixed height]\label{thm:limit}
For each integer \(k\ge2\), the numbers \(f_k(n)=A(k,n)/n^3\)
converge to a number \(L_k\) satisfying
\[
        \frac{1}{12}\le
        L_k=\inf_{N,P}\left(\frac{I(P)}{N^3}+\frac{k}{N}\right)\le 38,
\]
where \(N\) is any positive integer and \(P\) consists of \(k\)
permutations of \([N]\), with no column condition. For every \(n\ge k\),
\[
        -\frac{k}{n}\le f_k(n)-L_k
                  \le\frac{k}{2\sqrt n}+\frac{2k(k+1)}{n}.
\]
\end{theorem}

The error bound gives \(f_k(n)-L_k=o(1)\) even when \(k\)
varies with \(n\), provided \(k=o(\sqrt n)\). The lower constant
in Theorem~\ref{thm:limit} comes from~\cite{PL010}.

Any list of permutation rows certifies an upper bound for \(L_k\).
The correction depends on the width of that list. For example, the
two rows \(01,10\) have zero imbalance. Omitting the correction
would force \(L_2=0\).

\subsection{Two finite estimates}
\begin{proposition}\label{prop:cosine}
For a Latin rectangle with \(2\le k\le n\),
\[
                 I(P)\ge \frac{n^3}{12}\left(\tau-\frac{k}{n}\right)
                             +\frac{n(k-3)}{24}.
\]
At \(k=\lfloor \tau n\rfloor\) and \(n\ge24\) this gives
\(A(k,n)\ge n^2/96\).
\end{proposition}

\begin{proposition}\label{prop:upper}
For integers \(k,q\ge2\) with \(qk\le(q-1)(n-1)\),
\[
                            A(k,n)\le 2^{46}q^4 n^3 .
\]
\end{proposition}
For \(0<\beta<1\), take \(q>1/(1-\beta)\). The condition then holds
for all \(2\le k\le\beta n\) once \(n\ge(q-1)/(q(1-\beta)-1)\).

\begin{proof}[Proof of Theorem~\ref{thm:main} from the propositions]
The excess of the first lower bound over the desired one equals
\[
             \frac{n}{24}\big((2n-1)(\alpha n-k)+\alpha n-3\big)
             \ge 0 .
\]
Since \(\tau<2/3\), we have \(4k\le 3(n-1)\) when \(n\ge9\).
Use \(q=4\) in Proposition~\ref{prop:upper}.
\end{proof}

The lower coefficient can be halved to cover both roundings of
\(\alpha n\). If also \(n\ge\lceil 2/(\tau-\alpha)\rceil\), then
\(\lceil\alpha n\rceil\le (\alpha+\tau)n/2\), and we can apply
Theorem~\ref{thm:main} with \((\alpha+\tau)/2\).

\subsection{Why column repair matters}
Each row lists symbols in column order, so \(0231\) has position list
\(0,3,1,2\). The rows \(0123\) and \(0231\) start with the same symbol.
Rearrange the first two entries of each row. Putting \(1,2\) in
column zero forces \(0,0\) in column one. Choosing \(0,2\) instead gives the Latin rows
\(0123\) and \(2031\). In lexicographic pair order their six
distances \(D_{xy}\) are \(3,3,4,4,3,3\), so \(I=8/3\).
We return to this example in the comparison with earlier designs.

Our construction has two tasks. First we make the distances close
to their target for permutation rows. We need the same rows to
spread the occurrences of every symbol across the width. This lets
us enforce the column condition inside intervals of length about
\(\sqrt n\) for fixed \(q\). Second we must bound the change in score.
Charging every displacement in absolute value could cost order
\(n^{7/2}\) at linear height. We retain the order of each pair as a
sign, allowing cancellation over rows. Pairs close enough to reverse
order are few enough to pay for separately.

\section{A cosine test for imbalance}\label{sec:cosine}

\begin{proof}[Proof of Proposition~\ref{prop:cosine}]
Only the row permutations enter this estimate. We use Ma and Zhang's
top direction for perfect balance~\cite[Theorem~1]{MaZhang}, a sine
in cut coordinates and a cosine in symbol weights. We retain the
exact diagonal term in the signed estimate of~\cite{PL010}.

For real weights \(w_x\) with \(\sum_x w_x=0\) and \(|w_x|\le1\), put
\[
 E_j=-\sum_{x,y}w_xw_y|P_j(x)-P_j(y)|,\qquad
 S_j(r)=\sum_{P_j(x)<r}w_x .
\]
Write \(D_{xy}=\sum_j|P_j(x)-P_j(y)|\) and \(c=k(n+1)/3\).
Subtracting \(c\) from every \(D_{xy}\) leaves the total energy
unchanged. Since \(D_{xx}=0\), separating the diagonal gives
\begin{equation}\label{eq:cos-diagonal}
 \sum_j E_j
 =c\sum_x w_x^2-2\sum_{x<y}w_xw_y(D_{xy}-c)
 \le c\sum_x w_x^2+2I(P).
\end{equation}

Each distance counts the cuts separating its endpoints. At cut \(r\)
the two sides have weights \(S_j(r)\) and \(-S_j(r)\), so counting
both orders gives the cut identity of~\cite{trureturing}, used in~\cite{PL010},
\[
 E_j=2\sum_{r=1}^{n-1}S_j(r)^2 .
\]
The successive differences of \(S_j\) are the weights in row order.
Since \(S_j(0)=S_j(n)=0\),
\[
 \sum_x w_x^2
 =\sum_{r=0}^{n-1}\bigl(S_j(r+1)-S_j(r)\bigr)^2
 \le 4\sum_{r=1}^{n-1}S_j(r)^2=2E_j .
\]

Fix a row \(a\), set \(\theta=\pi/n\), and take
\(w_x=\cos((P_a(x)+\tfrac12)\theta)\).
The differences
\(\mbox{$\sin((r+1)\theta)$}-\sin(r\theta)\) telescope, giving
\[
 S_a(r)=\frac{\sin(r\theta)}{2\sin(\theta/2)} ,
\]
so the weights sum to zero. The same telescoping at twice the angle
gives \(\sum_{r=0}^{n-1}\cos(2r\theta+b)=0\) for every \(b\), since
\(\sin\theta\ne0\) even for \(n=2\). Taking \(b=\theta\) and \(b=0\)
and using \(2\sin(\theta/2)\le\theta\), we obtain
\[
 \sum_x w_x^2=\sum_{r=1}^{n-1}\sin^2(r\theta)=\frac n2,\qquad
 E_a=\frac{n}{4\sin^2(\theta/2)}\ge\frac{n^3}{\pi^2}.
\]
Using \(E_j\ge n/4\) for the other rows in~\eqref{eq:cos-diagonal}
yields
\[
 2I(P)\ge\frac{n^3}{\pi^2}+\frac{(k-1)n}{4}-\frac{kn(n+1)}6 .
\]
Dividing by two and collecting powers of \(n\) gives the first claim.
For the second, \(k=\lfloor \tau n\rfloor\) gives
\(I(P)\ge n(\tau n-3)/24\) by the same calculation used in the proof of
Theorem~\ref{thm:main} with \(\alpha=\tau\). Since \(\tau\ge 3/8\), this is
at least \(n^2/96\) for \(n\ge24\).
\end{proof}

\section{Two cyclic grids}\label{sec:grid}

We first construct permutation rows, allowing a symbol to occupy the
same column in different rows. Each symbol follows an arithmetic
progression on a cyclic grid. Folding the grid controls the total
distance between two progressions. Sorting then turns the ranks into
positions. To estimate the cost of sorting we keep the signs of the
position errors until we have summed over the rows.

\paragraph{Choosing the grids.}
Write $\sigma_{-1}(m)=\sum_{d\mid m}1/d$ for $m\ge1$. Counting multiples gives
\[
 \frac{1}{k-1}\sum_{i=1}^{k-1}\sigma_{-1}(i)
 =\frac{1}{k-1}\sum_{d=1}^{k-1}\frac{\lfloor(k-1)/d\rfloor}{d}
 \le \sum_{d=1}^{k-1}\frac1{d^2}\le 2,
\]
where for $d\ge2$ we use $1/d^2\le 1/(d-1)-1/d$.
Choose positive integers $a,b$ with $a+b=k$ minimizing
$\sigma_{-1}(a)+\sigma_{-1}(b)$. By averaging, this sum is at most four.
Splitting the rows into groups of sizes $a,b$ thus gives two useful
bounds for each group size $m$. With $\phi$ denoting Euler's totient,
\begin{equation}\label{eq:grid-divisors}
 \frac{m}{\phi(m)}\le 2\sigma_{-1}(m)\le 8,\qquad
 \sum_{\ell=0}^{m-1}\frac{\gcd(m,\ell)^2}{m^2}
 =\sum_{M\mid m}\frac{\phi(M)}{M^2}\le \sigma_{-1}(m)\le 4.
\end{equation}
Indeed, by inclusion-exclusion the first ratio is the product of
$(1+1/p)/(1-1/p^2)$ over primes dividing $m$. The numerators expand
over the squarefree divisors, and the product of the denominators is
at least $\prod_{i=2}^m(1-1/i^2)=(m+1)/(2m)$. For the second estimate,
exactly $\phi(M)$ residues have $\gcd(m,\ell)=m/M$.
At $m=1$ the sole residue $0$ is a unit and $\phi(1)=1$.

\paragraph{The rows.}
In each group choose for every $x\in[n]$ a uniform residue $U_x$
and a uniform unit $V_x$ modulo $m$, all choices independent within
and across groups. Use representatives in $[m]$ and put
\begin{equation}\label{eq:grid-layout}
 \begin{aligned}
 Z_j(x)&=(U_x+jV_x)\bmod m &&(0\le j<m),\\
 F(z)&=2\min(z,m-z), & W(z)&=F(z)-\mathbf{1}_{\{2z\ge m\}},\\
 r_j(x)&=W(Z_j(x)), & T_j(x)&=\frac{n}{m}r_j(x).
 \end{aligned}
\end{equation}
We use the permutation $W$ of Williams~\cite{Williams} and the modified form
$F$ as given by Wang, Xiao and Xu \cite[(2.1)--(2.2)]{WangXiaoXu}.
The values of $W$ run through the evens in increasing
order and then the odds in decreasing order. Each symbol therefore
visits every rank once in its group, since $V_x$ is a unit.
In row $j$ sort the symbols by $(r_j(x),x)$ in lexicographic order.
Write $P_j(x)$ for the resulting position and $T_j(x)$ for the ideal
position in \eqref{eq:grid-layout}.

\begin{lemma}\label{lem:grid}
For $2\le k\le n$, there is a split $k=a+b$ into positive
integers with $\sigma_{-1}(a),\sigma_{-1}(b)\le4$ for which the two groups
together satisfy $\E I(P)\le 38n^3$.
\end{lemma}

\begin{proof}
Fix distinct symbols $x,y$. Within one group write
$D_T=\sum_{j=0}^{m-1}|T_j(x)-T_j(y)|$ and define $D_P$ similarly.

\emph{Ideal distances.}
Put $B(z)=z(m-z)$, reducing arguments modulo $m$.
For $d=\gcd(m,v)$ and $t=u\bmod d$ we have
\[
 \begin{aligned}
 m|F(u)-F(v)|&=2B(u+v)+2B(u-v)-B(2u)-B(2v),\\
 \frac1m\sum_{j=0}^{m-1} B(u+jv)&=\frac{m^2-d^2}{6}+t(d-t).
 \end{aligned}
\]
For the first identity change signs and interchange the arguments
to reduce to $0\le v\le u\le m/2$, then expand. For the second,
each $t+di$ with $0\le i<m/d$ occurs $d$ times, so summing the
quadratic gives the formula. The mean differs from $m^2/6$ by at
most $d^2/6$ since $0\le t(d-t)\le d^2/4$.

Hold the path of $x$ fixed. For either sign, \eqref{eq:grid-divisors}
gives
\[
 \E\gcd(m,V_x\pm V_y)^2
 \le \frac{1}{\phi(m)}\sum_{\ell=0}^{m-1}\gcd(m,\ell)^2\le 32m.
\]
This includes zero differences. A doubled unit has gcd at most two
with $m$. Summing the first identity over the two paths and dividing
by $m$ expresses the sum of folded distances as a combination of four
means with coefficients $2,2,-1,-1$. Thus its expected absolute
deviation from $m^2/3$ is at most $(128m+8)/6$. Replacing $F$ by $W$
changes each distance by at most one. Scaling by $n/m$ and adjusting
the target gives
\begin{equation}\label{eq:grid-ideal}
 \E\left|D_T-\frac{m(n+1)}{3}\right|
 \le \frac{n}{m}\frac{128m+8}{6}+n+\frac m3\le 24n.
\end{equation}

\emph{Dependence across rows.}
For a fresh path $Z_j=(U+jV)\bmod m$, let $X_j=\mathbf{1}_{\{Z_j\in S_j\}}$,
where each $S_j$ is a fixed union of at most two disjoint intervals in
$[m]$. For rational weights $c_j$ we claim
\begin{equation}\label{eq:grid-variance}
 \Var\left(\sum_j c_jX_j\right)\le 32\sum_j c_j^2.
\end{equation}
First take $V$ uniform on all residues. For rows $j,\ell$ put
$d=\gcd(m,j-\ell)$ and $M=m/d$. The pair $(Z_j,Z_\ell)$ is uniform
over ordered pairs congruent modulo $d$. Indeed $Z_j$ is independent
of $V$ and $(\ell-j)V$ is uniform on the multiples of $d$.
Under this all-residue law, given the common class, the two residues
are independent and uniform there. This also covers $j=\ell$, when the
class is a singleton.

Each interval meets any two classes in counts differing by at most
one. Hence the conditional means of $X_j$ as the class varies lie
in an interval of length at most $2/M$. Their variance is at most
$1/M^2$, by measuring squared deviations from the midpoint.
The same holds for $X_\ell$. By conditional independence their
covariance is the covariance of the conditional means, of absolute
value at most $1/M^2$ by Cauchy--Schwarz. For fixed $j$ these bounds
sum to at most four by \eqref{eq:grid-divisors}. Expanding the
variance and using $2|c_jc_\ell|\le c_j^2+c_\ell^2$ gives the bound
$4\sum_j c_j^2$. Every $Z_j$ is uniform for each fixed slope.
Conditioning on the event $\gcd(V,m)=1$ preserves the mean and
multiplies the expectation of the nonnegative centered square by
at most $m/\phi(m)\le8$. This proves \eqref{eq:grid-variance}.
For independent groups the variances add.

\emph{Sorting.}
Now condition on both endpoint paths. Let $c_j$ be $1$ if the key
of $x$ follows that of $y$ in row $j$, and $-1$ otherwise. This sign
agrees with that of $T_j(x)-T_j(y)$ whenever the latter is nonzero.
Even at tied ranks we thus have
\[
 D_P-D_T=\Delta_x-\Delta_y,\qquad
 \Delta_w=\sum_j c_j\bigl(P_j(w)-T_j(w)\bigr).
\]
For $w=x$ or $y$, $P_j(w)$ counts the symbols $z$ with $r_j(z)<t_{j,z}$,
where $t_{j,z}=r_j(w)+\mathbf{1}_{\{z<w\}}$. Keep these thresholds
fixed and draw fresh paths for all $n$ symbols, with ranks
$\widetilde r_j(z)$. Put
\[
 Y_z=\sum_j c_j\mathbf{1}_{\{\widetilde r_j(z)<t_{j,z}\}}.
\]
The inverse image under $W$ of an initial segment of ranks consists
of at most two intervals, one on each branch. Thus the $Y_z$ are
independent with variance at most $32m$ each by \eqref{eq:grid-variance}.
Uniformity of each rank gives
\[
 \left|\E Y_z-\sum_j c_j r_j(w)/m\right|
 =\left|\sum_j c_j\mathbf{1}_{\{z<w\}}/m\right|\le 1.
\]
Consequently $\sum_z Y_z$ has mean within $n$ of $\sum_j c_jT_j(w)$
and mean absolute deviation from its mean at most
$\sqrt{32nm}\le 3(n+m)$. Restoring the two fixed paths turns this
sum into $\sum_j c_jP_j(w)$ with its conditional law. Each restored
path changes at most one indicator per row, so the total change is
at most $2m$. Hence $\E|\Delta_w|\le 4n+5m$ under the conditioning.

Averaging and applying \eqref{eq:grid-ideal} bounds the expected
absolute deviation of $D_P$ from $m(n+1)/3$ by
$24n+2(4n+5m)=32n+10m$. The two targets add, so the triangle
inequality gives at most $64n+10k\le74n$ per pair. Summing over
the $n(n-1)/2$ unordered pairs gives the claimed bound.
\end{proof}

\section{Occurrences of a symbol in an interval}\label{sec:interval}

For a fixed symbol the conditional mean positions in each group form
a regular grid. An interval can gain too many entries only if many
of them cross an endpoint from far away.

\begin{lemma}\label{lem:sparse}
Let $2\le k<n$ and put $s=\lfloor\sqrt n\rfloor+1$.
There is a layout $P$ of $k$ row permutations with $I(P)\le 76n^3$
such that for every $x\in[n]$ and all integers $0\le l\le r\le n$,
\[
  \#\{j\in[k]:l\le P_j(x)<r\}
    \le \frac{k(r-l)}{n-1}+1300s .
\]
The columns may still contain repetitions.
\end{lemma}

\begin{proof}
\emph{A tail estimate.}
Let $Y=\sum_i Y_i$ be a finite sum of
independent random variables taking values in $\{0,\ldots,d\}$,
where $d$ is a positive integer. Write $\rho_d=1+1/d$, so
$2\le \rho_d^d\le3$ by the binomial theorem.
For either sign $\varepsilon\in\{-1,1\}$ and $h\ge0$,
\begin{equation}\label{eq:interval-tail}
  \Prob\{\varepsilon(Y-\E Y)\ge h\}
  \le \rho_d^{-h}
      \exp\left(\frac{9}{d^2}\sum_i\Var Y_i\right).
\end{equation}
Indeed, let $(Y_i')_i$ be an independent copy of $(Y_i)_i$ and put
$Y'=\sum_i Y_i'$. By convexity in $Y'$,
$\E\rho_d^{\varepsilon(Y-\E Y)}\le\E\rho_d^{\varepsilon(Y-Y')}$.
The latter expectation factors. For $Z=Y_i-Y_i'$ symmetry gives
\[
  \E\rho_d^{\varepsilon Z}
  =1+\frac12\E\left[\frac{(\rho_d^{|Z|}-1)^2}{\rho_d^{|Z|}}\right]
  \le 1+\frac{9}{d^2}\Var Y_i ,
\]
since $\rho_d^u-1\le 3u/d$ by geometric summation for integers
$0\le u\le d$, and $\E Z^2=2\Var Y_i$. Now use $1+v\le e^v$ on each
factor and apply Markov's inequality to obtain \eqref{eq:interval-tail}.

\emph{Crossings of one endpoint.}
In one group of $m$ rows from Section~\ref{sec:grid}, fix $x$ and
condition on $U_x,V_x$. All expectations and probabilities for this
group are now conditional. Each $y\ne x$ precedes $x$ in row $j$
with probability $(r_j(x)+\mathbf{1}_{\{y<x\}})/m$. Hence
\[
  \mu_j=\E P_j(x)=\frac{(n-1)r_j(x)+x}{m}.
\]
The $m$ means have spacing $(n-1)/m\ge1$, since the ranks of $x$
run through $[m]$.

Fix $t\in[n]$ and a sign $\varepsilon$. Among the rows in
$A=\{j:\varepsilon(t-\mu_j)\ge640s\}$, count a crossing if
$\varepsilon(P_j(x)-t)\ge0$. We bound the probability of at least
$s$ crossings. If $|A|<s$ this is zero. Otherwise take $i\in A$
with $\mu_i$ closest to $t$. Its rank is extreme among the ranks
in $A$, so the differences $D_j=|r_j(x)-r_i(x)|$ for $j\in A$
are distinct nonnegative integers. By spacing, a crossing in row $j$
requires $\varepsilon(P_j(x)-\mu_j)\ge640s+D_j$.

For a fixed $E\subseteq A$ of size $s$, let $Y_y$ count the rows of
$E$ in which $y$ precedes $x$. Then
\[
  Y=\sum_{y\ne x}Y_y=\sum_{j\in E}P_j(x),
  \qquad \E Y=\sum_{j\in E}\mu_j .
\]
The $Y_y$ are independent across symbols. Each comparison tests
an initial segment of ranks, whose inverse image under $W$ is a union
of at most two intervals. Thus \eqref{eq:grid-variance} with weights
$\mathbf{1}_E$ gives $\Var Y_y\le32s$, even though the comparisons
across rows can be dependent. If all rows of $E$ cross, the signed
deviation of $Y$ is at least $640s^2+\sum_{j\in E}D_j$. Applying
\eqref{eq:interval-tail} with $d=s$ and using $n\le s^2$ gives
\[
  \Prob\{\text{all rows of }E\text{ cross}\}
  \le e^{288s}2^{-640s}\prod_{j\in E}\rho_s^{-D_j}
  \le 2^{-20s}\prod_{j\in E}\rho_s^{-D_j}.
\]
The distinct exponents give $\sum_{j\in A}\rho_s^{-D_j}\le s+1$.
Sum over $E$ and expand the product to get
\[
  \Prob\{\text{at least }s\text{ crossings}\}
  \le 2^{-20s}\prod_{j\in A}(1+\rho_s^{-D_j})
  \le 2^{-20s}e^{s+1}\le 2^{-12s}.
\]

\emph{Simultaneous choice.}
The bound holds after averaging over $U_x,V_x$. The probability of any
failure over both groups, both signs and all $x,t$ is at most
$4n^2 2^{-12s}\le1/4$, since $n\le s^2$ and $s\le2^s$.
By Lemma~\ref{lem:grid} and Markov's inequality,
$\Prob\{I(P)>76n^3\}\le1/2$. Choose one outcome avoiding both failures.

For $l<r$ use the positive sign at $l$ and the negative sign at $r-1$.
In each group fewer than $2s$ occurrences in $[l,r)$ have means outside
$[l-640s,r+640s]$. By spacing, the enlarged interval contains at most
$1+m(r-l+1280s)/(n-1)$ means. Adding the two groups gives at most
\[
  2+4s+\frac{k}{n-1}(r-l+1280s)
  \le \frac{k(r-l)}{n-1}+1300s
\]
occurrences, since $k\le n-1$. The empty interval has load zero.
\end{proof}

\section{Assigning entries to bins}\label{sec:bins}

Fix the layout \(P\) from Lemma~\ref{lem:sparse}. We first assign each
entry to an interval of columns, leaving its precise position for the
next step. Rounding all positions to the centers of their intervals
could introduce a systematic error in the distances. We exchange
entries between adjacent intervals so that, away from the ends, each
assigned center has mean equal to the old position.

For a displacement array \(D\), put
\begin{equation}\label{eq:bins-cost}
  B_P(D)=\sum_{x,y\in[n]}
     \left|\sum_{j\in[k]}\epsilon_j(x,y)D_j(x)\right|,
  \quad
  \epsilon_j(x,y)=
  \begin{cases}
    -1 & P_j(x)<P_j(y),\\
     1 & P_j(x)\ge P_j(y).
  \end{cases}
\end{equation}
The sum is over ordered pairs, including the diagonal. For a pair
that keeps its order, the change in distance is linear in the two
displacements, with coefficients given by the old order in \(P\).

Take an integer \(q\ge2\) with \(qk\le(q-1)(n-1)\) and set
\(w=2^{18}q^2s\), where \(s=\lfloor\sqrt n\rfloor+1\). Suppose
\(4w\le n\), and write \(M=\lfloor n/w\rfloor-1\). Partition \([n]\)
into \(M\) ordinary bins \([iw,(i+1)w)\), \(i\in[M]\), and a final
bin \([Mw,n)\) of length in \([w,2w)\). The center of a bin
\([l,r)\) is \((l+r-1)/2\), the mean of its integer columns.

\begin{lemma}\label{lem:assign}
There is an assignment of entries to bins such that each bin of
length \(\ell\) receives exactly \(\ell\) entries from every row and
at most \(\ell\) occurrences of each symbol in total. With \(c_j(x)\)
the center assigned to symbol \(x\) in row \(j\), we have
\[
   |c_j(x)-P_j(x)|\le 2w,
   \qquad B_P(c-P)\le 4n^2sw+24knw^2 .
\]
\end{lemma}

\begin{proof}
Choose \(u_j\) independently and uniformly from \([2w]\) for each row.
In a row with choice \(u\), put
\[
   h(u)=\left\lfloor\frac{\max\{w-u,0\}}{2}\right\rfloor .
\]
At each boundary between ordinary bins exchange the \(h(u)\) entries
nearest the boundary on each side. The exchanges are disjoint since
\(2h(u)\le w\). Even when \(w\mid n\), the final bin takes no part.

For a bin \([l,r)\), let \(a,b\) be the exchange sizes at its left and
right ends, respectively, taking zero at inactive ends. The old
positions sent to this bin form the disjoint union
\begin{equation}\label{eq:bins-pieces}
   [l-a,l)\ \cup\ [l+a,r-b)\ \cup\ [r,r+b).
\end{equation}
Their number is \(r-l=\ell\). Each lies within \(2w\) of the center,
since the bin has length at most \(2w\) and the outer pieces have
length at most \(w/2\).

\emph{Capacity.}
Fix a symbol \(x\) and a bin, and let \(Y\) count its occurrences
assigned to that bin. For a fixed value \(u\) used in every row,
Lemma~\ref{lem:sparse} applied to the three intervals
in~\eqref{eq:bins-pieces} bounds this count by
\(k\ell/(n-1)+3900s\). Averaging over this common \(u\) gives the
mean for independent choices as well, since each row has the same
marginal law. Thus
\[
  \E Y\le (1-1/q)\ell+3900s\le\ell-2^{17}qs,
\]
using \(qk\le(q-1)(n-1)\) and \(\ell\ge 2^{18}q^2s\).
With independent choices \(Y\) is a sum of independent indicators,
so \(\Var Y\le\E Y\le 2w\). Apply~\eqref{eq:interval-tail} with
\(d=128q\) and deviation \(2^{17}qs=1024sd\). Since
\(9(2w)/d^2=288s\) and \((1+1/d)^d\ge2\), we get
\[
   \Prob\{Y>\ell\}\le e^{288s}2^{-1024s}\le 2^{-12s}.
\]
There are at most \(n^2\) choices of symbol and bin. The probability
of any overload is at most \(n^2 2^{-12s}\le 1/4\), since
\(n\le s^2\) and \(s\le 2^s\).

\emph{Mean displacement.}
Suppose the old position \(p\) lies in an ordinary bin with ordinary
neighbors on both sides. Let \(a,b\) now count the columns of that bin
strictly to the left and right of \(p\). Thus \(a+b=w-1\), and its
center is \(p+(b-a)/2\). A move left occurs when \(h(u)>a\), or
equivalently \(u<w-1-2a=b-a\). This gives \(\max\{b-a,0\}\) choices
out of \(2w\), each decreasing the center by \(w\).
The \(\max\{a-b,0\}\) choices that move right each increase the
center by \(w\). Hence the assigned center \(C(p)\) satisfies
\[
  \E[C(p)-p]
  =\frac{b-a}{2}
   -\frac{\max\{b-a,0\}}{2}
   +\frac{\max\{a-b,0\}}{2}=0 .
\]
To illustrate the exchange rule alone, take \(n=19\)
and \(w=4\). The entries in columns \(4\) and \(7\) leave their bin
for \(u=0,1,2\) out of eight choices, to the left and right
respectively. Their mean centers are \(4\) and \(7\). Columns \(11\)
and \(12\) stay on opposite sides of the inactive boundary and have
centers \(19/2\) and \(15\).

Every \(p\) with \(3w\le p\) and \(p+3w<n\) has the required
neighbors, since the last ordinary bin and the final bin together
occupy at most \(3w\) columns. Outside this range we use
\(|C(p)-p|\le 2w\). There are at most \(6w\) such positions per row,
even if the two end intervals overlap.

\emph{Signed cost.}
Write \(D=c-P\), and let \(e_x\) count the rows in which \(P_j(x)\)
lies outside the indicated range. For fixed \(x,y\), the sum
\(Z=\sum_j\epsilon_j(x,y)D_j(x)\) has \(|\E Z|\le 2we_x\).
Its summands are independent across rows and bounded in absolute
value by \(2w\). Consequently
\[
   \E|Z|\le |\E Z|+\sqrt{\Var Z}
      \le 2we_x+2w\sqrt{k}\le 2we_x+2ws .
\]
Each row is a permutation, so \(\sum_x e_x\le 6kw\). Summing over
the ordered pairs gives
\[
   \E B_P(c-P)\le 2n^2sw+12knw^2 .
\]
By Markov's inequality the probability of exceeding twice this bound
is at most \(1/2\). Together with the overload estimate this leaves
positive probability that both requirements hold.
\end{proof}

\section{Filling the bins}\label{sec:finish}

We now turn the assignment of Lemma~\ref{lem:assign} into a Latin
rectangle. The order of operations matters. First we avoid repetitions
in each column. Then we permute whole columns within each bin to make
the signed error small.

\subsection{One matching per column}
Fix a bin of length \(d\). Join row \(j\) to symbol \(x\) if that row
assigns \(x\) to the bin. Every row has degree \(d\), and every symbol
has degree at most \(d\). Add \(n-k\) auxiliary rows of degree \(d\),
using repeated edges if needed, to fill the \(d(n-k)\) unused incidences
on the symbol side. The resulting regular bipartite multigraph has a
perfect matching by Hall's theorem, since counting incident edges gives
at least as many neighbours as rows in any set of rows. Remove a perfect
matching and repeat. Use the \(d\) matchings as the columns, discarding
the auxiliary rows. Doing this in every bin puts each symbol once in
each row and at most once in each column.

\subsection{A common permutation}
Independently in each bin, permute its \(d\) columns uniformly, using
the same permutation in all rows. Write \(Q_j(x)\) for the resulting
positions and \(D_j(x)=Q_j(x)-c_j(x)\). Every offset has mean zero
and absolute value at most \(w\).

Fix a symbol \(x\). Within one bin the occurrences of \(x\) occupy
distinct columns, so their offsets form a sample without replacement.
If \(d>1\) and the population variance of the offsets is \(v\), the
covariance of two draws is \(-v/(d-1)\), since the sum of all \(d\)
draws is zero. For any weights \(u_j\) of absolute value at most one
and the rows \(J\) assigning \(x\) to this bin,
\[
 \E\left(\sum_{j\in J}u_jD_j(x)\right)^2
 =\frac{v}{d-1}\left(d\sum_{j\in J}u_j^2
                     -\left(\sum_{j\in J}u_j\right)^2\right)
 \le 2w^2 |J|.
\]
For a singleton bin all offsets vanish. Sum over independent bins,
take \(u_j=\epsilon_j(x,y)\), then use Cauchy--Schwarz. The expected
absolute value of this signed sum over all rows is at most
\(\sqrt{2k}\,w\le 2sw\). Summing over \(x,y\), we can fix a Latin
rectangle \(Q\) with
\[
                         B_P(D)\le 2n^2sw .
\]

\subsection{Pairs that change order}
Each position moves by at most \(4w\) from \(P\) to \(Q\). Indeed the
bin assignment only crosses boundaries between adjacent ordinary bins,
and the final bin has length at most \(2w\). Write \(\Delta=Q-P\).
For distinct \(x,y\), the change in their distance in row \(j\) is
\[
 \epsilon_j(x,y)\Delta_j(x)+\epsilon_j(y,x)\Delta_j(y)
\]
unless they reverse order. A reversal requires old distance at most
\(8w\), and the error in the display is then at most \(16w\).
In one row there are at most \(n(16w+1)/2\) such unordered pairs.
Summing first over rows for each pair, then taking absolute values
and using \(\Delta=(c-P)+D\), gives
\begin{align*}
 I(Q)&\le I(P)+B_P(c-P)+B_P(D)+136knw^2 \\
     &\le 76n^3+160knw^2+6n^2sw
      \le 76n^3+166n^2w^2 .
\end{align*}
Here \(s\le w\) and \(k\le n\). Since \(s^2\le 4n\), we have
\(w^2\le 2^{38}q^4n\). This proves the bound \(2^{46}q^4 n^3\)
when \(4w\le n\).

If \(n<4w\), use \(k\) consecutive cyclic shifts of a single row.
Each pair contributes at most \(kn\), so
\(I\le n^4\le 16n^2w^2\le 2^{46}q^4n^3\). This finishes the proof of
Proposition~\ref{prop:upper}.

\clearpage
\section{Comparing widths at fixed height}\label{sec:limit}

\begin{proof}[Proof of Theorem~\ref{thm:limit}]
Fix \(n\ge k\) and a list \(P\) as in the infimum. For each new
symbol \(x\in[n]\), draw an old symbol \(g(x)\) independently and
uniformly from \([N]\). In row \(j\), sort the new symbols by
\((P_j(g(x)),x)\), breaking ties by the new symbol. Write \(R_j(x)\)
for the resulting position, starting at zero. Put \(a=n/N\).

\emph{Positions.}
Condition on \(P_j(g(x))=p\). The rank \(R_j(x)\) counts how many
other symbols precede \(x\). The \(n-1\) indicators are independent
and their success probabilities are \((p+1)/N\) for symbols below
\(x\), and \(p/N\) for symbols above it. The mean is
\(((n-1)p+x)/N\) and the variance is at most \(n/4\). The mean is
within \(1+a/2\) of \(a(p+1/2)\). By Cauchy--Schwarz,
\[
 \E\bigl|R_j(x)-a(P_j(g(x))+1/2)\bigr|\le 1+a/2+\sqrt{n}/2.
\]
Split the columns into intervals of length \(k\), merging any remainder
with the last full interval. In each interval of length \(d\ge k\)
every symbol occurs at most \(k\) times. The matching argument
of Section~\ref{sec:finish} gives a Latin rectangle \(Q\) by moving
each entry within its own interval, hence by at most \(2k\).

\emph{Distances.}
Put \(c_m=k(m+1)/3\). For distinct \(x,y\), the ordered pair
\((g(x),g(y))\) is uniform on \([N]^2\). The diagonal has probability
\(1/N\) and distance zero. Thus
\[
  \E\bigl|D_{g(x)g(y)}(P)-c_N\bigr|
        =\frac{2I(P)}{N^2}+\frac{c_N}{N}.
\]
Within a row the midpoint corrections cancel in the difference of
two positions. Bounding the change in distance by the sum of the two
position errors, we get
\begin{align*}
 \E|D_{xy}(Q)-c_n|
 &\le a\left(\frac{2I(P)}{N^2}+\frac{c_N}{N}\right)
       +|ac_N-c_n|+2k(2k+1+a/2+\sqrt n/2)\\
 &\le \frac{2n I(P)}{N^3}+k(\sqrt n+4k+3+2a).
\end{align*}
Here \(c_N/N\le 2k/3\) and \(|ac_N-c_n|=k|a-1|/3\).
Sum over the \(\binom n2\) pairs and take an outcome at most the
average. Dividing by \(n^3\) gives
\[
 f_k(n)\le\frac{I(P)}{N^3}+\frac{k}{N}
            +\frac{k}{2\sqrt n}+\frac{2k(k+1)}{n}.
\]
Take the infimum in \(N,P\). The reverse estimate follows by using
\(N=n\) and a minimizing Latin rectangle in the infimum. Both errors
tend to zero. Finally, by Lemma~\ref{lem:grid} there are permutation
rows with \(I(P)\le38N^3\) at every \(N>k\). Sending \(N\) to infinity
gives \(L_k\le38\). For the other direction, apply the bound
\(12A(k,n)\ge n^3-n-2kn(n+1)\) of~\cite{PL010}. Dividing by
\(12n^3\) and taking the limit at fixed \(k\) gives \(L_k\ge1/12\).
\end{proof}

\begin{corollary}\label{cor:slow}
Let \(U(k,n)\) be the minimum of \(I\) over all lists of \(k\)
permutations of \([n]\), allowing repetitions in a column. If
\(k=k(n)\ge2\) and \(k=o(\sqrt n)\), then
\[
       \frac{U(k,n)}{n^3}-L_k\longrightarrow0,
       \qquad
       \frac{A(k,n)}{n^3}-L_k\longrightarrow0.
\]
\end{corollary}
\begin{proof}
Taking \(N=n\) in the infimum gives \(L_k-k/n\le U(k,n)/n^3\).
The Latin minimizer is among the admissible lists once \(n\ge k\).
Thus both ratios lie between the same bounds in Theorem~\ref{thm:limit},
and the two errors tend to zero.
\end{proof}

\paragraph{A finite comparison.}
Take three rows of width four. The table gives the symbols in column
order and the deviations in pair order \(01,02,03,12,13,23\).
\[
\begin{array}{c|c|c}
 \text{rows} & (D_{xy}-5)_{x<y} & I\\ \hline
 0123,\ 0312,\ 2031 & (0,1,0,0,-1,0) & 2\\
 0123,\ 3012,\ 2301 & (-2,1,0,0,1,0) & 4
\end{array}
\]
The first list repeats \(0\) in its first column. The second is Latin.
Of the \(24^3\) lists with named symbols, 576 are Latin. Checking one
representative per relabeling class gives minima 2 overall and 4
among Latin rectangles.

\section*{Related work}

The spatial balance problem asks for all the \(D_{xy}\) to agree
\cite{diaz}. The size of the least possible total discrepancy
carries information even when perfect balance is impossible.
Li and Ganesh~\cite[Proposition~6 and Remark~7]{LiGanesh} draw
independent row permutations and then repair column clashes. Their
upper coefficient grows on the scale \(\sqrt{k}\).
In our initial rows the occurrences of one symbol are dependent
within each group. That dependence lets the folded distances average
accurately over the group. The variance estimate in
\eqref{eq:grid-variance} controls how much of the gain survives
sorting, and supplies the interval estimate for the repair.

Wang, Xiao and Xu~\cite{WangXiaoXu} use Williams transformations
to maximize the minimum distance in Latin hypercubes. In that language symbols are design points and
rows are coordinates. A close earlier construction is due to Yuan,
Yin, Xu and Liu~\cite[Algorithm~1 and Corollary~2]{Yuan}.
They take the first \(n/2\) columns of a Latin square. Reading each
design column as the positions in one row gives a Latin rectangle,
since a design point has distinct entries. At \(n=4\) their modulus
\(16\) gives the position lists \(0123,1302\), hence exactly the
displayed rows \(0123,2031\) of our example.

For powers of two \(n\ge4\) and \(n=p-1\) with \(p\ge5\) prime,
their minimum distance is at least \(n^2/6\). At this height the
mean is \(n(n+1)/6\). Since total excess equals total deficit, their
bound already gives \(I\le n^2(n-1)/6\). The new construction covers
the full range of heights in Theorem~\ref{thm:main}
at every eligible width.

Li and Ganesh~\cite[Proposition~10]{LiGanesh} proved convergence
for two rows and gave a formula for the limit in terms of permutons.
Sampling and ranking at fixed height is familiar in permutation limits. Borga and Lin~\cite[Propositions~2.6--2.7]{BorgaLin}
use this operation to approximate high-dimensional permutons.
Section~\ref{sec:limit} compares two finite widths directly. It
allows repeated draws and bounds the cost of imposing the column
condition.

For fixed \(k\), the earlier estimate
\(12I\ge n^3-n-2kn(n+1)\) of~\cite{PL010} gives a stronger leading
lower constant than Proposition~\ref{prop:cosine}. For two rows,
\cite{PL011} gives sharper specialized estimates. The distinction is
visible at \(k=3n/5\) with \(5\mid n\). The right side of the earlier
inequality is negative, whereas Theorem~\ref{thm:main} gives a
positive multiple of \(n^3\) from \(n=10\).
Ma and Zhang~\cite{MaZhang} established the coefficient \(6/\pi^2\)
in a necessary height bound for perfect balance. The cosine argument
above uses their direction to quantify the imbalance below this
ratio.

\paragraph{Concluding remarks.}
The upper estimate loses a factor \(q^4\) as the available space in
each bin decreases. The lower coefficient tends to zero as the height
ratio approaches \(6/\pi^2\). Thus the estimates do not determine the
order at that ratio. Even at a fixed ratio below it, the best cubic
coefficient remains a separate question.

\clearpage
\section*{Verification}

The main statements are in \path{Statement.lean}. For Theorem~\ref{thm:main},
\path{formal/Cubic.lean} gives the explicit constants using symbol
positions. See \path{formal/EntryCubic.lean} for the equivalent column
condition and uniform order on displayed entries. Lean also checks
attainment, both roundings and the lower bound at the critical floor.

The finite estimates are in \path{formal/FirstRow.lean} and
\path{formal/Broad.lean}. The formal construction uses finite averages.
For \eqref{eq:interval-tail} Lean uses integer powers of rationals
for both crossing directions at \(d=s\) and for overload at
\(d=128q\). See \path{formal/StripWitness.lean} for Lemma~\ref{lem:assign}.

For Theorem~\ref{thm:limit} see \path{formal/LimitEntries.lean} and
\path{formal/MedianLimit.lean}, which incorporates the bound
from~\cite{PL010}. The formal proof replaces one comparison by an
independent draw to bound a rank. Section~\ref{sec:limit} uses its
conditional mean. See \path{formal/LimitTracks.lean} for
Corollary~\ref{cor:slow}.

The examples and historical comparisons are separate.
\path{verification/examples.py} checks the finite examples,
including all \(3\times4\) lists up to relabeling.

\def\releaseurl{https://github.com/troytsv/project-lemma/releases/tag/latin-rectangle-heights-v1.0.0}
\par\smallskip\noindent{\small\hfill\ttfamily\href{\releaseurl}{\releaseurl}\hfill\null\par}

\paragraph{Contributions.}
Troy Valiyaparampil directed the research and set the verification standards.
OpenAI Codex developed the proofs, wrote the Lean formalization and
checking programs, ran the checks and drafted the paper.
Gemini Neon reviewed the mathematics and presentation.

\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}